\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Sp}{\mathcal{S}}
\newcommand{\KK}{\mathcal{K}}
\newcommand{\rate}{\mathcal{L}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Diss}{\operatorname{Diss}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\pure}{\gamma_0}
\newcommand{\tp}{^{\mathsf T}}
\newcommand{\mtp}{^{-\mathsf T}}
\newcommand{\Tk}{\mathsf{T}}
\newcommand{\Sk}{\mathsf{S}}
\allowdisplaybreaks[1]
\title{Entropic uncertainty with position--momentum correlations for $n$ modes: Gaussian states are optimal}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The entropies of position and momentum satisfy $h(x)+h(p)\ge n\ln(\pi e)$ for $n$ modes ($\hbar=1$). We study how much this bound improves when positions and momenta are correlated. All statements are for states with finite second moments. First, for the joint entropies of any sets $Y_j$ of commuting quadratures of $n$ modes, any weights $w_j\ge0$ and any matrix $Q\ge0$, the sum $\sum_jw_jh(Y_j)+\operatorname{Tr}Q\Gamma$, where $\Gamma$ is the covariance matrix, is never below its infimum over pure Gaussian states. It follows that a recent upper bound on all corrections that depend only on the covariance matrix is the exact optimum for every $n$. Second, $h(x)+h(p)\ge n\ln(\pi e)+nG(N(y))$ for the $n$ mixed quadratures $y=(Kx+SK^{-\mathsf T}p)/\sqrt2$, where $K$ is invertible, $S$ is a diagonal matrix of signs, $N(y)$ is the entropy power of $y$, and $G(v)=\ln(v+1/(4v))$ for $v\le1/2$ and $G(v)=0$ otherwise. The function $G$ is optimal. A version with the single eigenvalues of the covariance matrix of $y$ fails for mixed signs. For one mode the second result is stronger than a recently conjectured relation, which was proved before by another method, and we determine all equality cases of both. We also derive an entanglement criterion and give a non-Gaussian state that it detects, while the entropic criterion at the same quadratures and all criteria based on second moments do not. The proof uses weak measurements that, to leading order and on average, do not raise any of the entropies.
\end{abstract}

\section{Introduction}

Let $x$ and $p$ be the position and the momentum of one mode, with $\hbar=1$, and let $h$ be the differential entropy of the distribution found when a quadrature is measured. The entropic uncertainty relation \cite{bbm}
\begin{equation}\label{bbm}
h(x)+h(p)\ge\ln(\pi e)
\end{equation}
bounds how sharply position and momentum can both be known. For the joint entropies of $n$ modes the bound is $n\ln(\pi e)$ \cite{bbm}. It is stronger than the Heisenberg relation for the variances, and relations of this kind are used to detect entanglement with continuous variables \cite{walborn}. But it does not see correlations between $x$ and $p$. A pure Gaussian state with such correlations has a larger entropy sum and does not saturate \eqref{bbm}. How much larger must $h(x)+h(p)$ be if correlations are present, for one mode and for $n$ modes? Which states are optimal?

A correction by a function of the covariance matrix was proposed in \cite{hjc}. It was shown in \cite{wc} that this correction is too large for some mixed states, and a smaller one was conjectured there. Let $\sigma_x,\sigma_p$ be the standard deviations, $\sigma_{xp}$ the covariance, and
\begin{equation}\label{G}
G(v)=\ln\Bigl(v+\frac1{4v}\Bigr)\ \text{ for }0<v\le\tfrac12,\qquad G(v)=0\ \text{ for }v>\tfrac12 .
\end{equation}
The conjecture of \cite{wc} is
\begin{equation}\label{B}
h(x)+h(p)\ge\ln(\pi e)+G\bigl(\sigma_x\sigma_p-|\sigma_{xp}|\bigr).
\end{equation}
The argument of $G$ is the smallest variance of a mixed quadrature $y=(ax\pm p/a)/\sqrt2$ with $a>0$.

\subsection*{Known results}
\begin{itemize}
\item \emph{The conjecture.} In \cite{wc} relation \eqref{B} is proved up to an error of less than $\ln(5/4)$, and exactly for mixtures of Gaussian states; numerical tests are given for other states. For $n$ modes, \cite{wc} bounds every correction that depends only on the covariance matrix $\gamma$ from above by the smallest Gaussian mutual information between positions and momenta over the pure Gaussian states with covariance matrix $\pure\le\gamma$. No closed form is given in general, and this is left there for future work.
\item \emph{First proof.} The first public proof of \eqref{B} known to us is in \cite{issue877}. It uses the theorem of \cite{lieb} on Gaussian kernels. It is also stated there, without a full proof, that the argument covers $n$ modes with two complementary sets $x$, $p$ and a quadratic cost.
\item \emph{Several quadratures, one mode.} For one mode and any number (at least three) of pairwise non-parallel quadratures, the sharp lower bound for weighted sums of their entropies is proved in \cite{lian}, with all minimisers whenever the minimum is attained; they are pure Gaussian states. The method is a continuous measurement (quantum-state diffusion). A note added in \cite{wc} says that this result, if confirmed, might enable a full proof of \eqref{B}. Four quadratures with equal weights were treated in \cite{four}. In \cite{pcone} the one-mode results are extended to states without moment assumptions, for positive weights and with all minimisers.
\item \emph{Single quadratures, $n$ modes.} For $n$ modes and single quadratures with a nonsingular commutator matrix, it is proved in \cite{pcmany} that the infimum of the sum of the entropies is the infimum over pure Gaussian states. The method extends the one of \cite{lian} to $n$ modes, entangled states included, and needs no finite second moments.
\item \emph{Other functionals.} An inequality for $n$ modes and linear combinations of entropies that include the von Neumann entropy is proved in \cite{dpt}. For pure states its constant is not sharp in our situation; for one mode it is short by $\ln(e/2)$, according to \cite{lian}. In \cite{gao} it is shown that the Gaussian value of the entanglement of formation bounds all states with the same covariance matrix from below, by convexity along geodesics of pure Gaussian states.
\end{itemize}

\subsection*{Results}
All our statements are for states with finite second moments.
\begin{enumerate}
\item \emph{Gaussian states minimise, for $n$ modes} (Theorem \ref{main}). Take any sets $Y_1,\dots,Y_k$ of commuting quadratures, full or partial, weights $w_j\ge0$ and a quadratic cost $\tr Q\Gamma$ with $Q\ge0$. Then $\sum_jw_jh(Y_j)+\tr Q\Gamma$ is never below its infimum over pure Gaussian states. If $Q>0$ the minimum exists and all pure minimisers are Gaussian. As a consequence, the upper bound of \cite{wc} on corrections that depend only on the covariance matrix is the exact optimum for every number of modes (Corollary \ref{opt}).
\item \emph{An uncertainty relation for $n$ modes} (Theorem \ref{nmode}). For $y=(Kx+SK\mtp p)/\sqrt2$ with $K$ invertible and $S$ a diagonal matrix of signs,
\[h(x)+h(p)\ge n\ln(\pi e)+nG(N(y)),\qquad N(y)=\frac{e^{2h(y)/n}}{2\pi e}.\]
No larger function can replace $G$. If $S$ has mixed signs, the version with the single eigenvalues of the covariance matrix of $y$ is false (Proposition \ref{counter}).
\item \emph{One mode} (Theorem \ref{one}, Corollary \ref{equality}). For every $y=(ax\pm p/a)/\sqrt2$
\begin{equation}\label{A}
h(x)+h(p)\ge\ln(\pi e)+G(N(y)).
\end{equation}
Since $N(y)\le\Var y$, this contains \eqref{B}, and it is strictly stronger when $y$ is not Gaussian and $N(y)<\frac12$. We determine all equality cases of \eqref{A} and \eqref{B}.
\item \emph{An entanglement criterion} (Theorem \ref{ent}), which adds one more pair of local settings to the entropic criterion of \cite{walborn}. An explicit non-Gaussian entangled state violates it, but passes the older test at the same quadratures and every test based on second moments (Proposition \ref{example}). The older test at other, rotated quadratures does detect that state, so the gain is modest.
\end{enumerate}

\subsection*{What is new and what is not}
To our knowledge the following is new: Theorem \ref{main} for joint entropies and with the quadratic cost in this generality, with a full proof; its consequence for the bound of \cite{wc}; Theorem \ref{nmode} and Proposition \ref{counter}; the form \eqref{A} with the entropy power; and the criterion of Theorem \ref{ent} with its example. The following is not.
\begin{itemize}
\item The conjecture \eqref{B} was proved before in \cite{issue877}. Relation \eqref{A} and its equality cases also follow from \cite{lian} in about half a page, see Section \ref{onemode}.
\item For sums of entropies of single quadratures the reduction to Gaussian states was known from \cite{pcmany}, by a closely related method. Theorem \ref{main} adds joint entropies of whole commuting sets, arbitrary weights and commutators (one of the two proofs in \cite{pcmany} has weights, for balanced directions only), and the quadratic cost. Since $h(x)\le\sum_ih(x_i)$, the same lower bound is a stronger statement for the joint entropies than for the sums. On the other hand, \cite{pcmany} does not need finite second moments and our proof does.
\item For two complementary sets $x$, $p$ and a quadratic cost, Theorem \ref{main} was stated before in \cite{issue877}, without a full proof. Corollary \ref{opt} uses only this case.
\item The minimisers in Theorem \ref{six} are known from \cite{lian} and \cite{pcone}. We give an independent proof.
\end{itemize}

\subsection*{Idea of the proof}
Measure a quadrature very weakly. Averaged over the outcomes, the state is only displaced at random, which raises the entropies a little. The outcome gives information, which lowers them. If the measured quadratures are chosen according to the covariance matrix, the balance is never positive, for all commuting sets at once. The average quadratic cost does not grow either, and it stays constant only for pure Gaussian states. So a minimiser must be Gaussian. This is the discrete form of the idea in \cite{lian}, which \cite{pcmany} had already extended to $n$ modes for single quadratures.

The uncertainty relation follows by a tangent line. As a function of $\ln v$ the function $G$ is convex. Its tangent at $\ln N(y)$ turns the relation into a weighted sum of three entropies, and Theorem \ref{main} reduces this to pure Gaussian states. For these, a matrix minimisation separates the $n$ modes.

For the equality cases there is no quadratic cost, and the first-order argument does not suffice. There we show that a non-Gaussian minimiser would lead to a contradiction at second order after a small change of the functional.

\subsection*{How far the cited work was read}
Of \cite{wc} we read the main text except parts of its Section III, and not the appendices; \cite{issue877} in full; of \cite{lian} the introduction, the main theorems and one corollary, but not the proofs; of \cite{four} the introduction and the main theorem; of \cite{gao} the abstract only; of \cite{pcmany} the first proof in full and the main parts of the second; of \cite{pcone} the summaries. What we say about \cite{dpt} rests on \cite{lian}, and what we say about \cite{hjc} rests on \cite{wc}. The references \cite{bbm,lieb,simon,walborn} are cited as standard sources and were not read again. Zenodo was searched only through the index OpenAlex. Earlier criteria of the type of Theorem \ref{ent} were not searched for separately. The older relations for $n$ modes and for two vectors of quadratures that are cited in \cite{wc} were not compared in detail.

\section{Setting}\label{setting}

\subsection*{Modes and states}
Let $R=(x_1,\dots,x_n,p_1,\dots,p_n)$ be the position and momentum operators of $n$ modes on $L^2(\R^n)$, with $[R_a,R_b]=iW_{ab}$ and $W=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$ in $n\times n$ blocks. A \emph{quadrature} is a real linear combination of the $R_a$. Let $\Sp$ be the space of all $\varphi\in L^2(\R^n)$ with $x_i\varphi,p_i\varphi\in L^2$ for all $i$, with its natural norm. A \emph{state} is a density operator $\rho$ with finite second moments. Its spectral decomposition $\rho=\sum_i\lambda_i|\psi_i\rangle\langle\psi_i|$ then has $\psi_i\in\Sp$ for $\lambda_i>0$, and $\sum_i\lambda_i\av{R_a^2}_{\psi_i}<\infty$.

\subsection*{Covariance}
Let $\Gamma_{ab}=\frac12\av{\{R_a-\av{R_a},R_b-\av{R_b}\}}$ be the symmetrised covariance matrix. The uncertainty relation $\Gamma+iW/2\ge0$ implies $\Gamma>0$. By Williamson's normal form $\Gamma=MDM\tp$ with $M$ symplectic and $D$ diagonal with the symplectic eigenvalues, each occurring twice, all at least $\frac12$. Since $W\Gamma^{-1}W\tp=MD^{-1}M\tp$,
\begin{equation}\label{cov}
4\Gamma\ge W\Gamma^{-1}W\tp .
\end{equation}
Equality holds iff all symplectic eigenvalues are $\frac12$, and this holds iff the state is a pure Gaussian state (displaced ones included). For $n=1$, \eqref{cov} says $\det\Gamma\ge\frac14$.

\subsection*{Commuting sets}
A \emph{commuting set} is a vector $Y=NR$ of $m$ commuting quadratures, where $N$ is a real $m\times2n$ matrix of rank $m$ with $NWN\tp=0$. So $1\le m\le n$, and $Y$ need not be a full set of $n$ quadratures. $Y$ has a joint probability density $r_Y$ on $\R^m$, the entropy $h(Y)=-\int r_Y\ln r_Y$, the covariance matrix $V=N\Gamma N\tp$, the Fisher matrix $I_Y=\int(\nabla r_Y)(\nabla r_Y)\tp/r_Y$ and the entropy power
\[N(Y)=\frac{e^{2h(Y)/m}}{2\pi e}.\]
For given $V$ the Gaussian law has the largest entropy, so $N(Y)\le(\det V)^{1/m}$. One can complete $Y$ to $n$ commuting quadratures $(Y,Z)$ and write wave functions as functions of $(Y,Z)$. The \emph{marginal} of a function of $(Y,Z)$ is its integral over $Z$. So $r_Y$ is the marginal of $|\varphi|^2$.

\subsection*{A function of one variable}
For $|t|\le1$ let
\[L(t)=\tfrac12(1+t)\ln(1+t)+\tfrac12(1-t)\ln(1-t)=\sum_{k\ge1}\frac{t^{2k}}{2k(2k-1)} .\]
Then $t^2/2\le L(t)\le t^2/2+t^4$. The entropy of a law with the two probabilities $\frac12(1\pm t)$ is $\ln2-L(t)$.

\subsection*{Textbook facts}
We use Williamson's normal form; Stam's inequality $N(Y)\tr I_Y\ge m$; the theorems of Sobolev and Rellich; the criterion of de la Vall\'ee Poussin for uniform integrability; and Weyl's inequality for eigenvalues. We also need the following facts.
\begin{itemize}
\item[(a)] \emph{Entropies are finite.} For a unit vector $\varphi\in\Sp$ the function $g=r_Y^{1/2}$ is in $H^1(\R^m)$ with $4\int|\nabla g|^2=\tr I_Y\le C\tr\Gamma$ by Lemma \ref{fisher} below. By Sobolev's theorem $r_Y\in L^q$ for some $q>1$, so $r\ln r$ is integrable over $\{r>1\}$. Over $\{r<1\}$ use $-u\ln u\le u|y|+e^{-|y|-1}$ and the second moment.
\item[(b)] \emph{Continuity.} Let $\varphi_k\to\varphi$ in $L^2$, all unit vectors, with bounded norms in $\Sp$. Then $h(Y)(\varphi_k)\to h(Y)(\varphi)$. Indeed the densities converge in $L^1$, are bounded in $L^q$ and have bounded second moments. By the two bounds in (a) the functions $r\ln r$ are uniformly integrable and tight.
\item[(c)] \emph{Compactness.} Bounded sets of $\Sp$ are relatively compact in $L^2$ (Rellich). If moreover $\av{\Psi(x_i)}$ and $\av{\Psi(p_i)}$ are bounded for all $i$ and some $\Psi\ge0$ with $\Psi(s)/s^2\to\infty$ as $|s|\to\infty$, the set is relatively compact in $\Sp$.
\item[(d)] \emph{Concavity for countable mixtures.} Let $\rho=\sum_i\lambda_i|\psi_i\rangle\langle\psi_i|$ and let $r_i$ be the density of $Y$ in $\psi_i$. Then $h(Y)(\rho)\ge\sum_i\lambda_ih(Y)(\psi_i)$, with equality iff all $r_i$ with $\lambda_i>0$ agree. To see this let $F(u)=-u\ln u$, which is strictly concave. So $F(\sum\lambda_ir_i)\ge\sum\lambda_iF(r_i)$ at each point, and we integrate. Sum and integral may be exchanged because $\sum\lambda_i\int|F(r_i)|<\infty$. Indeed the integral of the positive part of $F(r_i)$ is bounded by second moments as in (a). That of the negative part is this integral minus $h(Y)(\psi_i)$, where $-h(Y)(\psi_i)\le C+C\ln(1+\tr I_i)\le C+C\ln(1+C\tr\Gamma_i)$ by Stam's inequality and Lemma \ref{fisher}. The left side is at most the entropy of a Gaussian law and hence finite.
\end{itemize}
Here and below $C$ denotes constants that depend only on the matrices $N$ and on $n$; they may change from place to place.

\section{Weak measurements do not raise the entropies on average}\label{weak}

Let $\varphi\in\Sp$ be a unit vector, $v\in\R^{2n}$, $A=v\cdot R$ and $\eps>0$. Put
\[E_\pm=\tfrac1{\sqrt2}(\cos\eps A\pm\sin\eps A),\qquad p_\pm=\norm{E_\pm\varphi}^2,\qquad\varphi_\pm=E_\pm\varphi/\sqrt{p_\pm}.\]
Since $E_+^2+E_-^2=1$, this is a measurement with two outcomes $\pm$ and probabilities $p_\pm$. For small $\eps$ it disturbs $\varphi$ only a little, and $p_\pm\to\frac12$. Displacement operators map $\Sp$ to itself, so $\varphi_\pm\in\Sp$. Averaged over the outcomes, the state becomes
\begin{equation}\label{avg}
\sum_\pm E_\pm|\varphi\rangle\langle\varphi|E_\pm=\frac12\sum_\pm e^{\pm i\eps A}|\varphi\rangle\langle\varphi|e^{\mp i\eps A},
\end{equation}
which is a random displacement. It shifts $R$ by $\pm\eps Wv$ and $Y=NR$ by $\pm\eps\ell$ with $\ell=NWv$. All terms $o(\eps^2)$ below are meant for one fixed $\varphi$ as $\eps\to0$; no uniformity in $\varphi$ is used.

With $r=r_Y$ let $\mu$ be the function on $\R^m$ defined by: $\mu r$ is the marginal of $\Rea(\bar\varphi A\varphi)$. This is the conditional mean of $A$ given $Y=y$. By the Cauchy--Schwarz inequality $\mu\in L^2(r)$.

\begin{lemma}\label{balance}
$\displaystyle\limsup_{\eps\to0}\eps^{-2}\Bigl[\sum_\pm p_\pm h(Y)(\varphi_\pm)-h(Y)(\varphi)\Bigr]\le\tfrac12\ell\tp I_Y\ell-2\Var_r(\mu)$.
\end{lemma}
\begin{proof}
Let $r_\pm=r(\cdot\pm\eps\ell)$ and $\bar r=(r_++r_-)/2$. This is the density of $Y$ in the averaged state \eqref{avg}. So $\sum p_\pm h(Y)(\varphi_\pm)=h(\bar r)-J$, where $J\ge0$ is the mutual information of $Y$ and the outcome, and the bracket is $[h(\bar r)-h(r)]-J$.

\emph{Gain.} Since $h(r_\pm)=h(r)$, we have $h(\bar r)-h(r)=\int\bar rL(t)$ with $t=(r_+-r_-)/(2\bar r)$. Let $g=r^{1/2}$ and $g_\pm=r_\pm^{1/2}$. Then
\[\bar r^2t^2=\tfrac14(r_+-r_-)^2=\tfrac14(g_+-g_-)^2(g_++g_-)^2\le(g_+-g_-)^2\bar r .\]
Hence
\[\int\tfrac12\bar rt^2\le\tfrac12\norm{g_+-g_-}^2\le\tfrac12(2\eps)^2\norm{\ell\cdot\nabla g}^2=\tfrac12\eps^2\,\ell\tp I_Y\ell .\]
The remainder is at most $\int\bar rt^4\le\int t^2(g_+-g_-)^2$, and this is $o(\eps^2)$. Indeed $(g_+-g_-)/\eps\to2\ell\cdot\nabla g$ in $L^2$ and $|t|\le1$; from every sequence $\eps\to0$ one can choose a subsequence along which $t\to0$ almost everywhere on $\{g>0\}$; and $\nabla g=0$ almost everywhere on $\{g=0\}$.

\emph{Loss.} Let $2\eps d_\eps$ be the marginal of
\[|E_+\varphi|^2-|E_-\varphi|^2=2\Rea\bigl(\overline{\cos(\eps A)\varphi}\,\sin(\eps A)\varphi\bigr).\]
As $\sin(\eps A)\varphi/\eps\to A\varphi$ in $L^2$, we have $d_\eps\to\mu r$ in $L^1$ and $\Delta:=p_+-p_-=2\eps\av A+o(\eps)$. The mutual information is $J=\int\bar rL(2\eps d_\eps/\bar r)-L(\Delta)$, so
\[J\ge2\eps^2\int\frac{d_\eps^2}{\bar r}-2\eps^2\av A^2-o(\eps^2).\]
The functional $(d,r)\mapsto\int d^2/r$ is convex and lower semicontinuous in $L^1$. So $\liminf J/\eps^2\ge2\int\mu^2r-2\av A^2=2\Var_r(\mu)$.
\end{proof}

\begin{lemma}\label{fisher}
$I_Y\le4\,(NW\Gamma^{-1}W\tp N\tp)^{-1}$. In particular $\tr I_Y\le C\tr\Gamma$ with $C$ depending only on $N$.
\end{lemma}
\begin{proof}
For $e\in\R^m$ take $u\in\R^{2n}$ with $NWu=e$ and let $A=u\cdot R-\av{u\cdot R}$. Differentiate the density of $Y$ along the displacement $e^{isA}$ at $s=0$. Up to a sign, $e\cdot\nabla r$ is the marginal of $2\Ima(\bar\varphi A\varphi)$. By the Cauchy--Schwarz inequality in $Z$, $(e\cdot\nabla r)^2\le4r$ times the marginal of $|A\varphi|^2$. Divide by $r$ and integrate: $e\tp I_Ye\le4u\tp\Gamma u$. The minimum of $u\tp\Gamma u$ under $NWu=e$ is $e\tp(NW\Gamma^{-1}W\tp N\tp)^{-1}e$. For the last claim take for $u$ a fixed linear function of $e$.
\end{proof}

\begin{proposition}[dissipation]\label{diss}
Let $v_1,\dots,v_{2n}$ be the columns of $\Gamma^{-1/2}$, so that $\sum_vvv\tp=\Gamma^{-1}$. For every commuting set $Y$ of size $m$ put
\[\Diss_Y(\varphi)=2m-\tfrac12\tr\bigl[(NW\Gamma^{-1}W\tp N\tp)I_Y\bigr].\]
Then $\Diss_Y(\varphi)\ge0$, and the following holds.
\begin{itemize}
\item[\rm(i)] The sum over these $v$ of the left sides in Lemma \ref{balance} is at most $-\Diss_Y(\varphi)$.
\item[\rm(ii)] $\displaystyle\sum_v\sum_\pm p_\pm\bigl(\Gamma(\varphi_\pm)-\Gamma(\varphi)\bigr)=\eps^2\bigl(W\Gamma^{-1}W\tp-4\Gamma\bigr)+o(\eps^2)$.
\end{itemize}
\end{proposition}
\begin{proof}
$\Diss_Y\ge0$ is Lemma \ref{fisher}.

(i) We have $\sum_v\ell\ell\tp=NW\Gamma^{-1}W\tp N\tp$. The variance of $\mu=\mu_v$ is at least that of its best linear approximation by $Y$: $\Var\mu_v\ge c_v\tp V^{-1}c_v$ with $c_v=\Cov(Y,v\cdot R)=N\Gamma v$. And $\sum_vc_v\tp V^{-1}c_v=\tr V^{-1}N\Gamma N\tp=m$.

(ii) Let $\tilde R=R-\av R_\varphi$. By \eqref{avg} the averaged second moments of $\tilde R$ grow by exactly $\eps^2(Wv)(Wv)\tp$, and the averaged mean $\sum_\pm p_\pm\av{\tilde R}_{\varphi_\pm}$ stays $0$. Moreover
\[p_+\av{\tilde R}_{\varphi_+}-p_-\av{\tilde R}_{\varphi_-}=\av{\cos(\eps A)\tilde R\sin(\eps A)+\sin(\eps A)\tilde R\cos(\eps A)}=2\eps\Gamma v+o(\eps).\]
So $\av{\tilde R}_{\varphi_\pm}=\pm2\eps\Gamma v+o(\eps)$. Subtract the squares of the means, $4\eps^2\Gamma vv\tp\Gamma+o(\eps^2)$ on average, and sum over $v$.
\end{proof}

\section{Gaussian minimisers for \texorpdfstring{$n$}{n} modes}\label{gauss}

\begin{theorem}\label{main}
Let $Y_1,\dots,Y_k$ be commuting sets of quadratures of $n$ modes, of any sizes, with no relation required between different sets. Let $w_j\ge0$ and let $Q\ge0$ be a real symmetric $2n\times2n$ matrix. For every state with finite second moments
\begin{equation}\label{thm}
\Phi:=\sum_jw_jh(Y_j)+\tr Q\Gamma\ \ge\ \inf\{\Phi\text{ over pure Gaussian states}\}.
\end{equation}
If $Q>0$, the infimum is finite and attained, and every pure minimiser is a pure Gaussian state; for a mixed minimiser this holds for each vector of its spectral decomposition.
\end{theorem}

If $Q$ is not positive definite the infimum can be $-\infty$, for example for one single set, or for $h(x)$ and $h(p)$ with different weights. Then \eqref{thm} is true but empty.

\begin{proof}
\emph{$Q>0$, pure states.} $\Phi$ is invariant under displacements, so we may use states with $\av R=0$. By Stam's inequality and Lemma \ref{fisher}, $h(Y_j)\ge-C-C\ln(1+\tr\Gamma)$, while $\tr Q\Gamma\ge c\tr\Gamma$ with $c>0$. So $\Phi$ is bounded below, and a minimising sequence is bounded in $\Sp$. By (c) a subsequence converges in $L^2$, and by (b) the entropies converge. The means converge too, and $\tr Q\Gamma$ is lower semicontinuous. Hence there is a minimiser $\varphi$ among the pure states.

For every $v$ and $\eps$ we have $\Phi(\varphi_\pm)\ge\Phi(\varphi)$. Average over $\pm$, sum over the $v$ of Proposition \ref{diss}, divide by $\eps^2$ and let $\eps\to0$:
\[0\le-\sum_jw_j\Diss_{Y_j}(\varphi)+\tr Q\bigl(W\Gamma^{-1}W\tp-4\Gamma\bigr)\le0 .\]
Both terms are at most $0$, by Lemma \ref{fisher} and \eqref{cov}, so both vanish. As $Q>0$ and $4\Gamma-W\Gamma^{-1}W\tp\ge0$, we get $4\Gamma=W\Gamma^{-1}W\tp$, and $\varphi$ is Gaussian by the equality case of \eqref{cov}.

\emph{$Q\ge0$, pure states.} Let $\delta>0$ and apply the first part to $Q+\delta\cdot1$. For a pure state $\psi$
\[\Phi(\psi)+\delta\tr\Gamma_\psi\ \ge\ \inf_{\text{pure Gaussian}}(\Phi+\delta\tr\Gamma)\ \ge\ \inf_{\text{pure Gaussian}}\Phi .\]
Let $\delta\to0$.

\emph{Mixed states.} By (d) the entropies are concave, and $\Gamma(\rho)\ge\sum_i\lambda_i\Gamma(\psi_i)$. So $\Phi(\rho)\ge\sum_i\lambda_i\Phi(\psi_i)$, and equality with the infimum forces each $\psi_i$ with $\lambda_i>0$ to be a minimiser.
\end{proof}

The right side of \eqref{thm} is a finite-dimensional problem, since for a pure Gaussian state $h(Y_j)=\frac12\ln\bigl((2\pi e)^{m_j}\det N_j\Gamma N_j\tp\bigr)$.

\begin{corollary}\label{hull}
Let $\mathcal E$ and $\mathcal E_G$ be the sets of vectors $(h(Y_1),\dots,h(Y_k))$ over all states and over all pure Gaussian states. Then $\mathcal E+[0,\infty)^k$ and $\mathcal E_G+[0,\infty)^k$ have the same closed convex hull.
\end{corollary}
\begin{proof}
A closed convex set that contains $u+[0,\infty)^k$ with each of its points $u$ is an intersection of half-spaces $\{w\cdot h\ge c\}$ with $w\ge0$. By Theorem \ref{main} with $Q=0$ the infimum of $w\cdot h$ over $\mathcal E$ and over $\mathcal E_G$ is the same.
\end{proof}

\subsection*{The best correction that depends only on the covariance matrix}
For an $n$-mode covariance matrix $\gamma$ let $B(\gamma)$ be the infimum of $h(x)+h(p)-n\ln(\pi e)$ over all states with covariance matrix $\gamma$. This is the largest correction to the relation $h(x)+h(p)\ge n\ln(\pi e)$ that depends on $\gamma$ only. For a pure Gaussian state with covariance matrix $\pure$ and position and momentum blocks $A_0$, $B_0$, the difference $h(x)+h(p)-n\ln(\pi e)$ is
\[F(\pure)=\tfrac12\ln\frac{\det A_0\det B_0}{\det\pure},\qquad\text{as }\det\pure=4^{-n}.\]
This is the mutual information between positions and momenta of the Gaussian law with covariance matrix $\pure$. Put
\[F_*(\gamma)=\min\{F(\pure):\pure\text{ pure Gaussian},\ \pure\le\gamma\}.\]
The minimum exists, because the set of these $\pure$ is compact and, by Williamson's normal form, not empty. It is shown in \cite{wc} that $B\le F_*$.

\begin{corollary}\label{opt}
$B(\gamma)=F_*(\gamma)$ for every $n$ and every $n$-mode covariance matrix $\gamma$.
\end{corollary}

For the proof we use the weighted geometric mean of positive matrices,
\[g_1\#_\lambda g_2=g_1^{1/2}\bigl(g_1^{-1/2}g_2g_1^{-1/2}\bigr)^\lambda g_1^{1/2},\qquad0<\lambda<1 .\]
Three standard facts are needed. First, $\det(g_1\#_\lambda g_2)=(\det g_1)^{1-\lambda}(\det g_2)^\lambda$. Second, $g_1\#_\lambda g_2\le(1-\lambda)g_1+\lambda g_2$, because $s^\lambda\le1-\lambda+\lambda s$ for $s>0$. Third, for a real matrix $N$ of full row rank
\begin{equation}\label{mean}
N(g_1\#_\lambda g_2)N\tp\le(Ng_1N\tp)\#_\lambda(Ng_2N\tp).
\end{equation}
To see this, let $X\!:\!Y=(X^{-1}+Y^{-1})^{-1}$ be the parallel sum, for which $z\tp(X\!:\!Y)z$ is the minimum of $a\tp Xa+b\tp Yb$ over $a+b=z$. If $z=N\tp e$ and $a,b$ are restricted to the range of $N\tp$, the minimum can only grow; so $N(X\!:\!Y)N\tp\le(NXN\tp)\!:\!(NYN\tp)$. From $s^\lambda=\frac{\sin\pi\lambda}\pi\int_0^\infty t^{\lambda-1}\frac s{s+t}\,dt$ we get $g_1\#_\lambda g_2=\frac{\sin\pi\lambda}\pi\int_0^\infty t^{\lambda-1}\,g_1\!:\!(t^{-1}g_2)\,dt$, and \eqref{mean} follows.

\begin{proof}[Proof of Corollary \ref{opt}]
\emph{$B\le F_*$} (the mixing argument of \cite{wc}). Let $\pure\le\gamma$ be pure Gaussian and $0<\theta<1$. With probability $1-\theta$ take the centred Gaussian state with covariance matrix $\pure$, and with probability $\theta$ the same state displaced by a random centred Gaussian vector with covariance matrix $(\gamma-\pure)/\theta$. The mixture has covariance matrix $\gamma$. Each of its two entropies is at most $-\theta\ln\theta-(1-\theta)\ln(1-\theta)$ plus the average of the entropies of the two components, and the entropy of the second component grows only like $\ln(1/\theta)$. So for $\theta\to0$ the entropies are at most those of $\pure$ plus $o(1)$.

\emph{$F_*$ is convex.} Let $\gamma=(1-\lambda)\gamma_1+\lambda\gamma_2$, let $g_i\le\gamma_i$ be optimal and let $g=g_1\#_\lambda g_2$. The matrices $2g_i$ are positive and symplectic. Real powers of a positive symplectic matrix $P$ are symplectic, since $W^{-1}PW=P^{-1}$. So $2g$ is positive and symplectic too, and $g$ is the covariance matrix of a pure Gaussian state. Also $g\le(1-\lambda)g_1+\lambda g_2\le\gamma$. By \eqref{mean}, applied to the position block and to the momentum block, $\ln\det NgN\tp\le(1-\lambda)\ln\det Ng_1N\tp+\lambda\ln\det Ng_2N\tp$. Hence $F_*(\gamma)\le F(g)\le(1-\lambda)F(g_1)+\lambda F(g_2)=(1-\lambda)F_*(\gamma_1)+\lambda F_*(\gamma_2)$. A convexity argument of the same kind is used in \cite{gao} for the entanglement of formation.

\emph{$B\ge F_*$ if all symplectic eigenvalues of $\gamma$ are above $\frac12$.} Then $\gamma$ is an interior point of the convex set of covariance matrices, on which $F_*$ is finite and convex. So there is a symmetric $Q$ with $F_*(\gamma')\ge F_*(\gamma)-\tr Q(\gamma'-\gamma)$ for all covariance matrices $\gamma'$. Since $F_*$ does not increase when a positive matrix is added to its argument, $Q\ge0$. For pure Gaussian $\pure$ we have
\[F(\pure)+\tr Q\pure\ge F_*(\pure)+\tr Q\pure\ge F_*(\gamma)+\tr Q\gamma .\]
By Theorem \ref{main} with the sets $x$ and $p$ and this $Q$, every state with covariance matrix $\gamma$ has $h(x)+h(p)-n\ln(\pi e)+\tr Q\gamma\ge F_*(\gamma)+\tr Q\gamma$.

\emph{Other $\gamma$.} Let $\rho$ have covariance matrix $\gamma$, and let $\rho_\delta$ arise from $\rho$ by random Gaussian displacements with covariance matrix $\delta\cdot1$. All symplectic eigenvalues of $\gamma+\delta\cdot1$ are above $\frac12$, so $h(x)+h(p)-n\ln(\pi e)\ge F_*(\gamma+\delta\cdot1)$ in $\rho_\delta$. For $\delta\to0$ the densities converge in $L^1$ and the second moments converge, and under these conditions the entropy is upper semicontinuous. $F_*$ is lower semicontinuous along $\gamma+\delta\cdot1$, by compactness of the sets $\{\pure\le\gamma+\delta\cdot1\}$. So the bound holds for $\rho$.
\end{proof}

For $n=1$ one has $F_*(\gamma)=G(\sigma_x\sigma_p-|\sigma_{xp}|)$, the function in \eqref{B}; see Remark \ref{closed}. We do not have a closed form for $n>1$.

\section{An uncertainty relation for \texorpdfstring{$n$}{n} modes}\label{relation}

With $v=e^t$ we have $v+1/(4v)=\cosh(t+\ln2)$. So $g(t):=G(e^t)$ equals $\ln\cosh(t+\ln2)$ for $t\le-\ln2$ and $0$ for larger $t$. This function is $C^1$, convex and non-increasing, with $g'(t)=\tanh(t+\ln2)\in(-1,0)$ for $t<-\ln2$.

\begin{theorem}\label{nmode}
Let $K$ be a real invertible $n\times n$ matrix, $S=\diag(\pm1,\dots,\pm1)$ and $y=(Kx+SK\mtp p)/\sqrt2$. These are $n$ commuting quadratures. For every $n$-mode state with finite second moments
\begin{equation}\label{chain}
\begin{aligned}
h(x)+h(p)&\ge n\ln(\pi e)+nG(N(y))\\
&\ge n\ln(\pi e)+nG\bigl((\det\Gamma_y)^{1/n}\bigr)\ge n\ln(\pi e)+nG\bigl(\tfrac1n\tr\Gamma_y\bigr),
\end{aligned}
\end{equation}
where $h(x)$, $h(p)$ are joint entropies, $N(y)=e^{2h(y)/n}/(2\pi e)$ and $\Gamma_y$ is the covariance matrix of $y$.

The function $G$ is optimal: for $K=1$, every $S$ and every $v>0$ there is a state with $N(y)=v$ and equality in the first inequality.
\end{theorem}
\begin{proof}
The $y_i$ commute because $K(SK\mtp)\tp-SK\mtp K\tp=S-S=0$. The second and the third inequality follow from $N(y)\le(\det\Gamma_y)^{1/n}\le\frac1n\tr\Gamma_y$ and the monotonicity of $G$. For the first one, the symplectic change $x\to Kx$, $p\to K\mtp p$ leaves $h(x)+h(p)$ unchanged, so let $K=1$.

\emph{Step 1: reduction to pure Gaussian states.} Fix a state $\rho$. Let $t_0=\ln N(y)$ in the state $\rho$ and $w=-2g'(t_0)\in[0,2)$. We claim that for all pure Gaussian states
\begin{equation}\label{tangent}
h(x)+h(p)+w\,h(y)\ge n\bigl[\ln(\pi e)+g(t_0)+\tfrac w2\bigl(\ln(2\pi e)+t_0\bigr)\bigr].
\end{equation}
By Theorem \ref{main} with the sets $x,p,y$ and the weights $1,1,w$, the same bound then holds for $\rho$. In $\rho$ we have $w\,h(y)=n\frac w2(\ln(2\pi e)+t_0)$. This cancels, and $h(x)+h(p)\ge n\ln(\pi e)+ng(t_0)$ remains, which is the first inequality in \eqref{chain}. Note that $w$ is fixed before Theorem \ref{main} is applied, so no concavity of $G(N(y))$ in the state is needed.

\emph{Step 2: formulas.} A centred pure Gaussian state is $\psi\propto\exp(-x\tp(M+i\Lambda)x/2)$ with $M>0$ and $\Lambda$ real symmetric. As $p\psi=(iM-\Lambda)x\psi$,
\[\Gamma_{xx}=\tfrac12M^{-1},\qquad\Gamma_{pp}=\tfrac12(M+\Lambda M^{-1}\Lambda),\qquad\Gamma_y=\tfrac14S\bigl[(S-\Lambda)M^{-1}(S-\Lambda)+M\bigr]S .\]
Put $T=M^{-1/2}\Lambda M^{-1/2}$, $U=M^{-1/2}SM^{-1/2}$ and $X=U-T$, all real symmetric. Then
\[h(x)+h(p)=n\ln(\pi e)+\tfrac12\ln\det(1+T^2),\qquad\det\Gamma_y=4^{-n}\,\frac{\det(1+X^2)}{|\det U|}.\]
For $w=0$ we have $g(t_0)=0$, and \eqref{tangent} follows from $\det(1+T^2)\ge1$. Let $w>0$.

\emph{Step 3: diagonalisation.} Fix $T$ and minimise $f(U)=\ln\det(1+(U-T)^2)-\ln|\det U|$ over all invertible real symmetric $U$ with the signature of $S$. By Weyl's inequality the ordered eigenvalues of $U-T$ and $U$ differ by at most $\norm T$. So $f\to+\infty$ when an eigenvalue of $U$ tends to $0$ or to $\pm\infty$, and a minimiser exists. There the derivative vanishes: $U^{-1}=2X(1+X^2)^{-1}$ with $X=U-T$. So $U$ is a function of $X$, and $U$, $X$ and $T=U-X$ commute. In a common eigenbasis let $u_i$ be the eigenvalues of this minimiser $U$ and $\tau_i$ those of $T$. By Sylvester's law of inertia $M^{-1/2}SM^{-1/2}$ has the signature of $S$ for every $M>0$. So every pure Gaussian state with this $T$ satisfies
\[h(x)+h(p)+w\,h(y)\ge n\ln(\pi e)+\tfrac{nw}2\ln(2\pi e)+\sum_i\Bigl[\tfrac12\ln(1+\tau_i^2)+\tfrac w2\ln v_i\Bigr],\quad v_i=\frac{1+(u_i-\tau_i)^2}{4|u_i|}.\]

\emph{Step 4: one eigenvalue.} Drop the index and let $s=(1+\tau^2)^{1/2}$. Then
\[4|u|v\ge s^2+u^2-2|u||\tau|\ge2|u|(s-|\tau|),\qquad\text{so }v\ge d:=\tfrac12(s-|\tau|).\]
As $(s-|\tau|)(s+|\tau|)=1$, we have $s=d+1/(4d)$ and $d\le\frac12$. So $\frac12\ln(1+\tau^2)=\ln s=G(d)\ge G(v)=g(\ln v)$. Since $g$ is convex and $g'(t_0)=-w/2$, we have $g(t)+\frac w2t\ge g(t_0)+\frac w2t_0$ for all $t$. Take $t=\ln v_i$ and sum over $i$. This is \eqref{tangent}.

\emph{Optimality.} Let $K=1$. In a product of one-mode states $h(x)$, $h(p)$ and $h(y)$ are sums. Let the $i$-th factor give equality in \eqref{A} with $a=1$ for its own sign $S_i$, and let all $N(y_i)$ be equal. Then $N(y)$ is their common value, and the $n$ one-mode equalities add up to equality in \eqref{chain}. By the last statement in Corollary \ref{equality}(i), each value $N(y)\in(0,\frac12)$ occurs for each sign. For $v\ge\frac12$ take $n$ equal uncorrelated pure Gaussian modes with $\frac12(\sigma_x^2+\sigma_p^2)=v$. Then $N(y)=v$ and $h(x)+h(p)=n\ln(\pi e)$.
\end{proof}

The part of Corollary \ref{equality}(i) used here for the optimality is a computation with Gaussian states in Section \ref{equalities} and does not depend on Theorem \ref{nmode}.

\begin{proposition}[no version for single eigenvalues when the signs are mixed]\label{counter}
Let $\lambda_i(\Gamma_y)$ be the eigenvalues of $\Gamma_y$. The inequality $h(x)+h(p)\ge n\ln(\pi e)+\sum_iG(\lambda_i(\Gamma_y))$ is false for $n=2$, $K=1$ and $S=\diag(1,-1)$.
\end{proposition}
\begin{proof}
Let $B=\bigl(\begin{smallmatrix}\cosh r&\sinh r\\\sinh r&\cosh r\end{smallmatrix}\bigr)$ with $r>0$. Then $SB^{-1}S=B$. Take the pure Gaussian state with $\Gamma_{xx}=\frac12BB\tp$, $\Gamma_{pp}=\frac12(BB\tp)^{-1}$ and $\Gamma_{xp}=0$. It has $h(x)+h(p)=2\ln(\pi e)$. As $S(BB\tp)^{-1}S=BB\tp$, we get $\Gamma_y=\frac12(\Gamma_{xx}+S\Gamma_{pp}S)=\frac12BB\tp$, with the eigenvalues $\frac12e^{\pm2r}$. So the right side is $2\ln(\pi e)+G(\frac12e^{-2r})=2\ln(\pi e)+\ln\cosh2r$, which is larger than the left side.
\end{proof}
This state has no correlation between $x$ and $p$. Since $\det\Gamma_y=\frac14$, it gives equality in the first two inequalities of \eqref{chain}. For $S=1$ the question is open.

\section{One mode: a stronger inequality}\label{onemode}

\begin{theorem}\label{one}
Let $a>0$ and $y=(ax\pm p/a)/\sqrt2$ with either sign. Every one-mode state with finite second moments satisfies \eqref{A}, that is $h(x)+h(p)\ge\ln(\pi e)+G(N(y))$ with $N(y)=e^{2h(y)}/(2\pi e)$. In particular it satisfies \eqref{B}.
\end{theorem}
\begin{proof}
\eqref{A} is Theorem \ref{nmode} with $n=1$ and $K=a$. As $N(y)\le\Var y$ and $G$ is non-increasing, $h(x)+h(p)\ge\ln(\pi e)+G(\Var y)$. Here $\Var y=\frac12(a^2\sigma_x^2+\sigma_p^2/a^2)\pm\sigma_{xp}$, and this is smallest for $a^2=\sigma_p/\sigma_x$ and the sign with $\pm\sigma_{xp}\le0$. The minimum is $\sigma_x\sigma_p-|\sigma_{xp}|$.
\end{proof}

If $y$ is not Gaussian, then $N(y)<\Var y$. As $G$ is strictly decreasing on $(0,\frac12]$, \eqref{A} is then strictly stronger than the bound with $\Var y$ whenever $N(y)<\frac12$.

Relation \eqref{B} was conjectured in \cite{wc}, and the first public proof known to us is \cite{issue877}. Relation \eqref{A} can also be derived from the one-mode inequality of \cite{lian} for the three quadratures $x,p,y$ with weights $1,1,w$, $0<w<2$, by the tangent argument in Step 1 above.

\section{One mode: equality cases}\label{equalities}

\begin{theorem}\label{six}
Let $n=1$, and let $w_1,\dots,w_k\ge0$, not all zero, be weights of single quadratures $Y_1,\dots,Y_k$. If a state attains the minimum of $\Phi=\sum_jw_jh(Y_j)$ over all states with finite second moments, it is a pure Gaussian state.
\end{theorem}

Since $h(cY)=h(Y)+\ln|c|$, parallel quadratures can be merged and their weights added. So let the $Y_j$ have different directions and positive weights. For one direction $\Phi$ is unbounded below, by squeezing. For two directions the same happens unless the two weights are equal; then a minimum exists. So the theorem has content for two directions with equal weights and for three or more directions. The statement is known: \cite{lian} proves it for three or more directions and derives the case of two directions from earlier work, and \cite{pcone} treats positive weights without moment assumptions. The proof below is independent of these. It is needed here because Theorem \ref{main} says nothing about minimisers for $Q=0$.

\subsection{First condition on a pure minimiser}\label{s1}
Let $\varphi$ be a pure minimiser, $Y=Y_j$, and let $P$ be a quadrature with $[Y,P]=i$. As in the proof of Theorem \ref{main}, $0\le-\sum_jw_j\Diss_{Y_j}(\varphi)$. So $\Diss_Y(\varphi)=0$, and $I_Y=4\det\Gamma/\Var Y$. This is equality in Lemma \ref{fisher}, where the minimum over $u$ is attained for $P'=P-cY$ with $c=\Cov(P,Y)/\Var Y$. For one mode there is no variable $Z$, and equality in the Cauchy--Schwarz inequality means $\Rea(\bar\varphi(P'-\av{P'})\varphi)=0$. Write $\tilde Y=Y-\av Y$ and $\tilde P=P-\av P$. Then $\Rea(\bar\varphi\tilde P\varphi)=c\,\tilde y\,|\varphi|^2$. With $e_k=\exp(ik\tilde Y)$, $k\in\R$, the numbers
\[\Tk_k:=\tfrac12\av{\{\tilde P,e_k\}},\qquad\Sk_k:=\av{\tilde Ye_k}\]
satisfy $\Tk_k=c\,\Sk_k$ for all $k$. Hence
\begin{equation}\label{q}
q_{kl}:=\Tk_k\Sk_l-\Tk_l\Sk_k=0\qquad\text{for all }k,l\in\R .
\end{equation}

\subsection{First-order change of this condition}\label{s2}
For $A=v\cdot R$, $v\in\R^2$, let $\partial_v$ denote the first-order change under $\varphi\to\varphi_\pm$:
\[\av O_{\varphi_\pm}=\av O\pm\eps\,\partial_v\av O+o(\eps),\qquad\partial_v\av O=\av{\{A,O\}}-2\av A\av O .\]
Here $\av{\{A,O\}}$ stands for $\langle A\varphi,O\varphi\rangle+\langle O^*\varphi,A\varphi\rangle$, which is defined for all $\varphi\in\Sp$ for the operators used below; second-order expressions such as $\av{P^2e_k}$ in Lemma \ref{rigid} are read in the same way.
We use this for $O\in\{Y,P,e^{ikY},\{P,e^{ikY}\},Ye^{ikY},|\chi\rangle\langle\chi|\}$ with a Schwartz function $\chi$. For these, $O$ and $O^*$ map $\Sp$ continuously to $L^2$. The expansion holds because the displacements $e^{\pm i\eps A}$ are strongly continuous on $\Sp$, so that $O\cos(\eps A)\varphi\to O\varphi$ and $O\sin(\eps A)\varphi\to0$ in $L^2$, while $\sin(\eps A)\varphi/\eps\to A\varphi$. Moreover $\partial_v\av O$ is continuous on $\Sp$. By \eqref{avg} the average of $\av O$ over the outcomes is an average over two displacements. So
\begin{equation}\label{second}
\sum_\pm p_\pm\av O_{\varphi_\pm}=\av O+\eps^2\,l_v(O)+o(\eps^2)
\end{equation}
with $l_v(O)$ continuous on $\Sp$ (for the projector, move the displacement to $\chi$). The function $q_{kl}$ is a smooth function of finitely many of these moments.

\begin{lemma}\label{rigid}
If a unit vector $\varphi\in\Sp$ satisfies \eqref{q} and $\partial_vq_{kl}(\varphi)=0$ for all $v\in\R^2$ and all $k,l$, then $\varphi$ is Gaussian.
\end{lemma}
\begin{proof}
$q_{kl}$ does not change under displacements or under $P\to P+\text{const}\cdot Y$. So let the means be $0$. The function $k\mapsto\Sk_k$ is not identically $0$, because $y|\varphi|^2$ is not. So \eqref{q} gives $\Tk_k=c\,\Sk_k$ with a constant $c$, which is real because $\Tk_{-k}=\overline{\Tk_k}$ and $\Sk_{-k}=\overline{\Sk_k}$. Replacing $P$ by $P-cY$ we may assume $c=0$. Write $\varphi$ as a function of $y$ and $P=-i\,d/dy$. Then $\Tk_k=0$ for all $k$, so $\Ima(\bar\varphi\varphi')=\Rea(\bar\varphi P\varphi)$ vanishes. Hence $\varphi$ has a constant phase on each component of the open set $\{\varphi\ne0\}$.

Take $v$ with $v\cdot R=P$ and write $\partial$ for $\partial_v$. Let $\varrho=|\varphi|^2$ and $\Pi=\av{P^2}$.
\begin{itemize}
\item $\partial\varrho=2\Rea(\bar\varphi P\varphi)=0$. So the moments $\av{e_k}$, $\av Y$ and $\Sk_k$ do not change to first order.
\item $\partial\av P=2\Pi$.
\item $\frac12\partial\av{\{P,e^{ikY}\}}=\frac12\av{P^2e_k+2Pe_kP+e_kP^2}=\int e_k\,(2|\varphi'|^2-\frac12\varrho'')\,dy$, where $\varrho''$ is taken as a distribution.
\end{itemize}
So $\partial\Tk_k=\int e_k\,[\,2|\varphi'|^2-\frac12\varrho''-2\Pi\varrho\,]\,dy$, and $0=\partial q_{kl}=(\partial\Tk_k)\Sk_l-(\partial\Tk_l)\Sk_k$. Choose $l$ with $\Sk_l\ne0$. Then $\partial\Tk_k=\beta\,\Sk_k$ for all $k$, with $\beta=\partial\Tk_l/\Sk_l$ independent of $k$. Again $\beta$ is real, because $\partial\Tk_{-k}$ and $\Sk_{-k}$ are the complex conjugates of $\partial\Tk_k$ and $\Sk_k$. By uniqueness of the Fourier transform
\[2|\varphi'|^2-\tfrac12\varrho''=(2\Pi+\beta y)\varrho\quad\text{as distributions.}\]

Put $f=|\varphi|$, a continuous function in $H^1$. Since the phase is locally constant, $|\varphi'|=|f'|$ almost everywhere. Let $J$ be a component of $\{f>0\}$. There $(ff')'=2f'^2-(2\Pi+\beta y)f^2$. So $ff'$ is absolutely continuous, $f'$ is continuous, $f$ is $C^2$, and
\[(\ln f)''=-(2\Pi+\beta y)\quad\text{on }J .\]
So $\ln f$ is a polynomial of degree at most $3$ on $J$. It is bounded on bounded sets, so $f$ cannot tend to $0$ at a finite end of $J$. Hence $J=\R$. Integrability at both ends gives $\beta=0$, and $\varphi$ is Gaussian.
\end{proof}

\subsection{A non-Gaussian pure state is not a minimiser}\label{s3}
Suppose $\psi$ is a pure non-Gaussian minimiser, and let $m_0=\Phi(\psi)$. We perturb $\Phi$ so that its minimiser stays near $\psi$ but violates a second-order condition. The objects are chosen in the following order, and each depends only on earlier ones.
\begin{enumerate}
\item \emph{$q$ and $c_0$.} By Section \ref{s1} $\psi$ satisfies \eqref{q}. By Lemma \ref{rigid} some $q=q_{kl}$ has $\partial_vq(\psi)\ne0$ for some $v$. From now on let $v$ run through the two columns of $\Gamma^{-1/2}$ of the current state. They form a basis of $\R^2$ and depend continuously on the state in $\Sp$. Choose $c_0>0$ with $\sum_v|\partial_vq(\psi)|^2>2c_0$.
\item \emph{$\Psi$.} Take an even function $\Psi\in C^2(\R)$ with $\Psi(0)=\Psi'(0)=0$ and $\Psi''(s)=\omega(|s|)$, where $\omega\ge0$ is continuous and non-decreasing to $\infty$ with $\omega(s)\le1+s^2$, such that $\Psi_0:=\av{\Psi(x)+\Psi(p)}_\psi<\infty$. It exists by the criterion of de la Vall\'ee Poussin, since $\omega$ may grow as slowly as needed.
\item \emph{$\KK$} is the set of unit vectors with $\av{\Psi(x)+\Psi(p)}\le7(1+\Psi_0)$. By (c) it is compact in $\Sp$, and $\psi\in\KK$.
\item \emph{$d_0>0$} is such that $\sum_v|\partial_vq(\varphi)|^2\ge c_0$ for all $\varphi\in\KK$ with $1-|\langle\psi|\varphi\rangle|^2\le2d_0$. It exists by compactness and continuity.
\item \emph{$\chi$} is a Schwartz unit vector with $d(\psi)\le d_0/4$, where $d(\varphi):=1-|\langle\chi|\varphi\rangle|^2$.
\item \emph{$C_1$} is the supremum over $\varphi\in\KK$ of $\frac12\sum_v|Wv|^2\av{\omega(|x|+1)+\omega(|p|+1)}$, and \emph{$C_2$} is the supremum over $\KK$ of $|\rate d|$, where $\rate$ denotes the second-order rate, summed over $v$; for an expectation value, $\rate\av O=\sum_vl_v(O)$ by \eqref{second}. Both are finite, since $\omega(s)\le1+s^2$ and $\sum_v|v|^2=\tr\Gamma^{-1}=\tr\Gamma/\det\Gamma\le4\tr\Gamma$.
\item \emph{$b_0>0$} is so small that $c_0-b_0C_2>b_0d_0C_1/(8(1+\Psi_0))$.
\item \emph{$M=4/(b_0d_0)$} and \emph{$\eta=b_0d_0/(8(1+\Psi_0))$}.
\item \emph{$\kappa\in(0,1]$} is sent to $0$ at the end.
\end{enumerate}
Define $b^+=\max(b,0)$ with
\[b=b_0\Bigl(\frac{d_0}2-d\Bigr)+\frac{|q|^2}{1+M|q|^2},\qquad F_\kappa=\Phi+\kappa\bigl(\eta\av{\Psi(x)+\Psi(p)}-b^+\bigr).\]

\emph{A minimiser of $F_\kappa$ and where it lies.} Among pure states $\Phi\ge m_0$, and $b^+$ is bounded. So along a minimising sequence $\av{\Psi(x)+\Psi(p)}$ is bounded. By (c) a subsequence converges in $\Sp$; $\Phi$ and $b^+$ are continuous, and the $\Psi$-term is lower semicontinuous. So $F_\kappa$ has a minimiser $\varphi_\kappa$ among the pure states. We have $q(\psi)=0$, so $b(\psi)\ge b_0d_0/4$, and $b\le b_0d_0/2+1/M=3b_0d_0/4$ everywhere. From $F_\kappa(\varphi_\kappa)\le F_\kappa(\psi)$ and $\Phi(\varphi_\kappa)\ge m_0$ we get
\[\eta\av{\Psi(x)+\Psi(p)}_{\varphi_\kappa}-b^+(\varphi_\kappa)\le\eta\Psi_0-\tfrac14b_0d_0 .\]
This has four consequences.
\begin{itemize}
\item $\eta\av{\Psi(x)+\Psi(p)}_{\varphi_\kappa}\le\eta\Psi_0+\frac34b_0d_0=\eta(\Psi_0+6(1+\Psi_0))$, so $\varphi_\kappa\in\KK$.
\item $b^+(\varphi_\kappa)\ge\frac14b_0d_0-\eta\Psi_0>0$, so $b=b^+>0$ at $\varphi_\kappa$. Hence $b_0(d(\varphi_\kappa)-d_0/2)<1/M=b_0d_0/4$, that is $d(\varphi_\kappa)<3d_0/4$.
\item $(1-|\langle\cdot|\cdot\rangle|^2)^{1/2}$ is a metric on rays. So $1-|\langle\psi|\varphi_\kappa\rangle|^2\le\bigl(\frac12\sqrt{3d_0}+\frac12\sqrt{d_0}\bigr)^2<2d_0$.
\item $\Phi(\varphi_\kappa)\le m_0+\kappa b_0d_0$.
\end{itemize}

\emph{Second-order condition.} Apply the step of Section \ref{weak} to the fixed vector $\varphi_\kappa$. We have $F_\kappa(\varphi_{\kappa,\pm})\ge F_\kappa(\varphi_\kappa)$, while $b^+\ge b$ at $\varphi_{\kappa,\pm}$ and $b^+=b$ at $\varphi_\kappa$. By \eqref{avg} the average of $\av{\Psi(x)+\Psi(p)}$ over the outcomes is an average over two displacements. For each $v$ it grows by at most $\frac12\eps^2|Wv|^2\av{\omega(|x|+1)+\omega(|p|+1)}$ once $\eps|Wv|\le1$. Dividing by $\eps^2$ and letting $\eps\to0$ we get
\[0\le-\sum_jw_j\Diss_{Y_j}(\varphi_\kappa)+\kappa\bigl(\eta C_1-\rate b(\varphi_\kappa)\bigr),\qquad\text{hence }\rate b(\varphi_\kappa)\le\eta C_1 .\]

\emph{The limit $\kappa\to0$.} A subsequence of $\varphi_\kappa$ converges in $\Sp$ to some $\varphi_0\in\KK$ with $\Phi(\varphi_0)=m_0$ and $1-|\langle\psi|\varphi_0\rangle|^2\le2d_0$. So $\varphi_0$ is a minimiser, and $q(\varphi_0)=0$ by Section \ref{s1}. Since $b$ is a smooth function of finitely many moments, $\rate b$ is continuous on $\Sp$: it consists of first derivatives of $b$ times the rates $l_v$ and of second derivatives of $b$ times products of the first-order changes $\partial_v$. Hence $\rate b(\varphi_0)\le\eta C_1$. At a point with $q=0$ the first derivatives of $|q|^2/(1+M|q|^2)$ vanish, and its second-order term is $\sum_v|\partial_vq|^2$. So by items 4, 6 and 7
\[\rate b(\varphi_0)=\sum_v|\partial_vq(\varphi_0)|^2-b_0\,\rate d(\varphi_0)\ge c_0-b_0C_2>\frac{b_0d_0C_1}{8(1+\Psi_0)}=\eta C_1 .\]
This is a contradiction. So every pure minimiser is Gaussian.

\subsection{Mixed minimisers}\label{s4}
Let $\rho=\sum_i\lambda_i|\psi_i\rangle\langle\psi_i|$ be a minimiser. By (d) all $\psi_i$ with $\lambda_i>0$ are minimisers. So they are pure Gaussian states, and they have the same law for each $Y_j$. There are at least two directions, as noted after the theorem.
\begin{itemize}
\item \emph{Three or more directions.} The means and variances in two directions give both means and two entries of $\Gamma$ in the frame of these directions. The variance in a third direction gives the covariance. So all $\psi_i$ have the same means and the same $\Gamma$, and they are equal.
\item \emph{Two directions, equal weights.} After a linear symplectic change and scaling, $\Phi=w(h(x)+h(p))+\text{const}$. For a pure Gaussian state $h(x)+h(p)=\ln(\pi e)+\frac12\ln(1+4\sigma_{xp}^2)$, so a minimiser has $\sigma_{xp}=0$. Again all $\psi_i$ have the same means and the same $\Gamma$, and they are equal.
\end{itemize}
So $\rho$ is a pure Gaussian state. This proves Theorem \ref{six}.\hfill\qedsymbol

\subsection{Equality in the two relations}

\begin{corollary}\label{equality}
\begin{itemize}
\item[\rm(i)] Equality in \eqref{A} for $y=(ax\pm p/a)/\sqrt2$ holds iff the state is a pure Gaussian state with either $\sigma_{xp}=0$, or $\sigma_p/\sigma_x=a^2$ and $\pm\sigma_{xp}<0$. In the second case every value $N(y)\in(0,\frac12)$ occurs, for each sign.
\item[\rm(ii)] Equality in \eqref{B} holds iff the state is a pure Gaussian state.
\end{itemize}
\end{corollary}
\begin{proof}
The change $x\to ax$, $p\to p/a$ reduces (i) to $a=1$. For a pure Gaussian state put $s=\sigma_x\sigma_p$, $c=\sigma_{xp}$ and $d=s-|c|$. Then $d(s+|c|)=s^2-c^2=\frac14$. So $2s=d+1/(4d)$, $d\le\frac12$ and
\begin{equation}\label{gaussone}
h(x)+h(p)=\ln(2\pi es)=\ln(\pi e)+G(d),\qquad N(y)=\Var y=\tfrac12(\sigma_x^2+\sigma_p^2)\pm c\ge d .
\end{equation}

(i) If equality holds in \eqref{A}, Step 1 in the proof of Theorem \ref{nmode} shows that the state minimises $h(x)+h(p)+w\,h(y)$ with $w=-2g'(t_0)\ge0$. By Theorem \ref{six} it is a pure Gaussian state. By \eqref{gaussone}, $G(d)=G(\Var y)$. If $d<\frac12$, then $\Var y=d$, because $G$ is strictly decreasing up to $\frac12$ and $G(d)>0$. So $\sigma_x=\sigma_p$ and $\pm c=-|c|<0$. If $d=\frac12$, then $c=0$.

Conversely, if $c=0$, then $d=\frac12$ and $\Var y\ge\frac12$, and both sides are $\ln(\pi e)$. If $\sigma_x=\sigma_p$ and $\pm c<0$, then $\Var y=d$, and equality holds by \eqref{gaussone}. For given $d\in(0,\frac12)$ this case is realised by $\sigma_x^2=\sigma_p^2=\frac12(d+1/(4d))$ and $|c|=\frac12(1/(4d)-d)$.

(ii) Choose $a$ and the sign so that $\Var y=\sigma_x\sigma_p-|\sigma_{xp}|$. Then
\[\ln(\pi e)+G(\Var y)\le\ln(\pi e)+G(N(y))\le h(x)+h(p).\]
Equality in \eqref{B} gives equality in \eqref{A}, so the state is a pure Gaussian state. The converse is \eqref{gaussone}.
\end{proof}

\begin{remark}\label{closed}
For $n=1$ the function of Corollary \ref{opt} is $F_*(\gamma)=G(\delta)$ with $\delta=\sigma_x\sigma_p-|\sigma_{xp}|$, as found in \cite{wc}. This can be seen as follows. By scaling let $\sigma_x=\sigma_p=\sigma$, and let $y=(x\pm p)/\sqrt2$ have variance $\delta=\sigma^2-|\sigma_{xp}|$. If $\pure\le\gamma$ is pure Gaussian, with $d$ as in \eqref{gaussone}, then $d\le\Var_{\pure}y\le\delta$, so $F(\pure)=G(d)\ge G(\delta)$. Equality is attained. For $\delta\ge\frac12$ take $\pure=\frac12\cdot1$. For $\delta<\frac12$ take $\pure$ with the eigenvectors of $\gamma$ and the eigenvalues $\delta$ and $1/(4\delta)$; the other eigenvalue of $\gamma$ is $\sigma^2+|\sigma_{xp}|\ge1/(4\delta)$, because $\det\gamma\ge\frac14$.
\end{remark}

\section{An entanglement criterion}\label{entanglement}

Consider two modes and let $x_\pm=(x_1\pm x_2)/\sqrt2$, $p_\pm=(p_1\pm p_2)/\sqrt2$. The quadratures $x_+$ and $p_-$ commute.

\begin{theorem}\label{ent}
If a two-mode state with finite second moments has a positive partial transpose, in particular if it is separable, then for all $a>0$ and both signs
\begin{equation}\label{D}
h(x_+)+h(p_-)\ge\ln(\pi e)+G(N(y)),
\end{equation}
where
\[y=\tfrac1{\sqrt2}\Bigl(ax_+\pm\frac{p_-}a\Bigr)=\tfrac12\Bigl[\Bigl(ax_1\pm\frac{p_1}a\Bigr)+\Bigl(ax_2\mp\frac{p_2}a\Bigr)\Bigr].\]
\end{theorem}
\begin{proof}
Partial transposition of mode 2 changes the sign of $p_2$ in the law of every quadrature. By assumption the result is a state. In it $x_+$ has the old law of $x_+$, $p_+$ has the old law of $p_-$, and $(ax_+\pm p_+/a)/\sqrt2$ has the old law of $y$. Apply Theorem \ref{one} to the mode $(x_+,p_+)$.
\end{proof}
With $G$ replaced by $0$ this is the known entropic criterion \cite{walborn}. The variable $y$ needs one more pair of local settings.

\begin{proposition}[a non-Gaussian example]\label{example}
Let $\psi=f^{1/2}$ as a wave function of the commuting quadratures $X=x_+$ and $Z=p_-$, with
\[f=0.99\,\mathcal N(0,C_0)+0.01\,\mathcal N(0,100\cdot1),\qquad C_0=\begin{pmatrix}0.6&-0.5\\-0.5&0.6\end{pmatrix},\]
where $\mathcal N(0,C)$ is the Gaussian density with covariance matrix $C$. This pure state violates \eqref{D} for $a=1$ and the sign $+$, so it is entangled. It satisfies the entropic criterion $h(x_+)+h(p_-)\ge\ln(\pi e)$, and no criterion that uses only first and second moments of $(x_1,x_2,p_1,p_2)$ detects it.
\end{proposition}
\begin{proof}
Let $\theta=0.01$ and $H=-\theta\ln\theta-(1-\theta)\ln(1-\theta)<0.0561$. For a density $(1-\theta)f_0+\theta f_1$
\[(1-\theta)h(f_0)+\theta h(f_1)\le h\le H+(1-\theta)h(f_0)+\theta h(f_1).\]
Let $y=(X+Z)/\sqrt2$ and $y'=(X-Z)/\sqrt2$. Under $C_0$ they are independent with variances $0.1$ and $1.1$.

\emph{The entropic criterion holds.} $h(X)$ and $h(Z)$ are at least the entropy of a Gaussian law with variance $0.6$. So $h(X)+h(Z)\ge\ln(\pi e)+\ln1.2>\ln(\pi e)$.

\emph{\eqref{D} is violated.} We have $h(X)+h(Z)-\ln(\pi e)\le\ln1.2+2H+0.01\ln(100/0.6)<0.346$. Also $\ln N(y)\le\ln0.1+2H+0.01\ln1000$, so $N(y)<0.120$ and $G(N(y))>G(0.120)>0.78$.

\emph{Second moments.} Let $\Gamma$ be the covariance matrix of $\psi$ and $\Gamma'$ that of its partial transpose, which is $\Gamma$ with the sign of $p_2$ changed. If $\Gamma'+iW/2\ge0$, there is a separable Gaussian state with covariance matrix $\Gamma$ \cite{simon}, and as all means are $0$, no criterion based on first and second moments can detect $\psi$. The conjugates of $X$ and $Z$ are $p_+$ and $-x_-$. As $\psi$ is real, these are uncorrelated with $X$ and $Z$, and their covariance matrix is $I/4$, where $I=\int\nabla f\,\nabla f\tp/f$ is the Fisher matrix of $f$. Under partial transposition $p_+$ and $p_-$ change places. So $\Gamma'$ splits into the mode $(x_+,p_+)$, with the covariance matrix of $(X,Z)$, and the mode $(x_-,p_-)$, with the covariance matrix $I/4$ up to order and sign. We need both determinants to be at least $\frac14$.
\begin{itemize}
\item First determinant: the variances are $0.99\cdot0.6+1=1.594$ and the covariance is $-0.495$, so the determinant is larger than $2.29$.
\item Second determinant: $f$ is even in $y$ and in $y'$ separately, so $I$ is diagonal in these coordinates. Each diagonal entry is at least the Fisher information of the marginal, which by Stam's inequality is at least $1/N(y)$ and $1/N(y')$, respectively. Here $N(y)<0.120$, and $\ln N(y')\le\ln1.1+2H+0.01\ln(100/1.1)$ gives $N(y')<1.29$. So the determinant is at least $1/(16\cdot0.120\cdot1.29)>0.40$.
\end{itemize}
All these moments are finite and $\nabla f^{1/2}\in L^2$, so $\psi\in\Sp$.
\end{proof}

\subsection*{What the example shows and what it does not}
The gain is over the entropic criterion \emph{at the same quadratures} $x_+$, $p_-$ and over all criteria based on second moments. The entropic criterion at other local quadratures does detect this state. Indeed $y=\frac12[(x_1+p_1)+(x_2-p_2)]$ and $-y'=\frac12[(p_1-x_1)-(p_2+x_2)]$ are the pair $(x_+,p_-)$ after a local rotation of each mode, and $N(y)N(y')<0.155<\frac14$.

For Gaussian states \eqref{D} gives nothing beyond the covariance criterion \cite{simon}, which is necessary and sufficient there. For example, a Gaussian state with $\Var x_+=\Var p_-=0.6$ and covariance $-0.4$ violates \eqref{D} and passes the entropic criterion at $x_+$, $p_-$. But $0.36-0.16=0.20<\frac14$, so the covariance criterion detects it too.

\section{Numerical checks}

We compared the statements with examples in floating point. No proof uses these computations.
\begin{itemize}
\item Relation \eqref{A} for 3000 random one-mode states, pure and mixed: no violation, smallest excess $4\cdot10^{-5}$.
\item The first inequality in \eqref{chain} for 1000 random entangled two-mode states with diagonal $K$ and all signs: no violation, smallest excess $5\cdot10^{-4}$. For 20000 random pure Gaussian states with $n=2$ and $3$ and general $K$: no violation, smallest excess $2\cdot10^{-3}$. Equality for a product state with the signs $(+,-)$ was confirmed.
\item Proposition \ref{counter} with $r=\frac12$: left side minus right side is $-0.433781=-\ln\cosh1$.
\item Proposition \ref{example}: $h(x_+)+h(p_-)-\ln(\pi e)=0.318$, $N(y)=0.118$, $G(N(y))=0.803$, $N(y')=1.243$, and the two determinants are $2.296$ and $0.555$.
\item The convexity of $F$ along the geometric mean in the proof of Corollary \ref{opt}, for 3000 random pairs of pure Gaussian states with $n=1$ to $3$: no violation.
\end{itemize}

\section{Open questions}
\begin{enumerate}
\item For $S=1$, is $h(x)+h(p)\ge n\ln(\pi e)+\sum_iG(\lambda_i(\Gamma_y))$? For $n=2$ and $3$ a numerical search over pure Gaussian states, which is not part of the published program, found no violation.
\item What are all equality cases of Theorem \ref{nmode}, and all minimisers in Theorem \ref{main} for $n>1$ when $Q$ is not positive definite?
\item Is there an entangled state that \eqref{D} detects and that is missed by the covariance criterion and by the entropic criterion at \emph{all} local quadratures?
\item Is there a closed form of $F_*(\gamma)$ in Corollary \ref{opt} for $n>1$?
\item Do the results for joint entropies hold for states with infinite second moments?
\item How close to a Gaussian state is a state with almost equality?
\end{enumerate}

\section*{Code}
The program for the numerical checks is at \url{https://github.com/ssenge/LAIF}, folder \path{laif/entropic-uncertainty-correlations}. The program uses an older numbering: its Theorem 3, Counterexample 4, Proposition 9 and Corollary 2a are Theorem \ref{nmode}, Proposition \ref{counter}, Proposition \ref{example} and Corollary \ref{opt} here.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}